\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Gal}{\mathrm{Gal}}
\title[The fourth line of the Grishkov--Logachev table]{On the fourth line of the Grishkov--Logachev table:\\ an obstruction and a candidate}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID 0009-0009-1526-1178}
\date{November 22, 2026}
\begin{document}
\begin{abstract}
In their survey of Anderson $t$-motives, Grishkov and Logachev tabulate Tate modules and Galois groups of abelian
varieties over $\Q$, of abelian varieties over $\F_q(\theta)$ and of Anderson $t$-motives over $\F_q(\theta)$, and ask
for an object giving a fourth line: Tate module $\F_q[\theta]_{\mathfrak L}^r$, Galois group $\Gal(\bar\Q/\Q)$. We show
by class field theory that no such object can have a Galois image comparable to that of a Drinfeld module: for every
number field $K$ and every continuous $\rho:\Gal(\bar K/K)\to\GL_r(\F[[\pi]])$, the pro-$p$ part of $\det\rho$ is a
free $\Z_p$-module of rank at most $[K:\Q]$, so the image of $\rho$ is never open. Over $\Q$ we classify the rank one
case: every continuous character is a finite twist of a power of the cyclotomic Iwasawa character. Combined with a
theorem of Hida, this shows that the mod $p$ Galois representations of Hida families attain the largest image
allowed, and we propose them as the natural candidates for the fourth line. Among the four lines of the table, the fourth is the only one in which the determinant forbids an open Galois image.
Finally, we show that the largest allowed image is attained in every rank $r$ with $p\ge4\lfloor r/2\rfloor+1$,
$p$ a regular prime: there are continuous $\rho:\Gal(\bar\Q/\Q)\to\GL_r(\F_p[[t]])$, unramified outside $p$ and
$\infty$, whose image meets $\SL_r(\F_p[[t]])$ in an open subgroup and whose determinant has a pro-$p$ part of rank
one. This is a characteristic $p$ analogue of a construction of Greenberg. These representations are the reductions
modulo $p$ of a family $\Gal(\bar\Q/\Q)\to\GL_r(\Z_p[[t]])$ all of whose non-zero specializations $t\mapsto x\in p\Z_p$
have open image in $\GL_r(\Z_p)$: as for Hida families, one family joins the first and the fourth lines. Using
subfields of $\Q(\mu_p)$, the results extend to most irregular primes; using known $p$-rational multiquadratic
fields, they hold in characteristic $3$ for $4\le r\le33$, $r\ne30,31$, and in characteristics $5$ and $7$ for
$2\le r\le65$, $r\ne62,63$. For these $(p,r)$, the determinant bound is attained over every number field $K$,
so it cannot be improved. Finally, the fourth line has no algebraic Frobenius elements: for a character with infinite
image, the values at Frobenius elements are transcendental over $\F_q(\theta)$ for all primes but at most one, and for
the Iwasawa character modulo $p$ they are algebraically independent; so an object of the fourth line whose Frobenius
characteristic polynomials have coefficients in $\F_q[\theta]$ has a determinant of finite order.
\end{abstract}
\maketitle

\section{The question}
Let $q$ be a power of a prime $p$, let $A=\F_q[\theta]$ and let $\mathfrak L\subset A$ be a prime of degree $d$. The
completion $A_{\mathfrak L}$ is isomorphic to $\F[[\pi]]$ with $\F=A/\mathfrak L\cong\F_{q^d}$. In \cite[\S6]{GL20}
the authors list the Tate modules and Galois groups of their objects:
\begin{center}
\begin{tabular}{lll}
abelian varieties over $\Q$ & $\Z_l^{2g}$ & $\Gal(\bar\Q/\Q)$\\
abelian varieties over $\F_q(\theta)$ & $\Z_l^{2g}$ & $\Gal(\F_q(\theta))$\\
Anderson $t$-motives over $\F_q(\theta)$ & $A_{\mathfrak L}^r$ & $\Gal(\F_q(\theta))$\\
? & $A_{\mathfrak L}^r$ & $\Gal(\bar\Q/\Q)$
\end{tabular}
\end{center}
and ask for an object giving the fourth line. Whatever this object is, it should give a continuous representation
$\rho:\Gal(\bar\Q/\Q)\to\GL_r(\F[[\pi]])$. In the third line the Galois image is large: the $\mathfrak L$-adic
character of the Carlitz module is surjective onto $A_{\mathfrak L}^\times$ \cite{Hay74}, and the adelic image of a
Drinfeld module of generic characteristic without complex multiplication is open \cite{PR09}. We show that nothing of
this kind can occur in the fourth line, determine the rank one case completely, and point to objects that attain the
largest possible image.

Throughout, $\F$ is a finite field of characteristic $p$, $\F[[\pi]]^\times=\F^\times\times U$ with
$U=1+\pi\F[[\pi]]$, and $\mathrm{pr}:\F[[\pi]]^\times\to U$ is the projection. For a number field $K$, $r_2(K)$ is the
number of complex places and $\delta_K\ge0$ the Leopoldt defect at $p$.

\section{Two facts about $U$}
\begin{lemma}\label{lem:U}
(1) $U$ is a torsion-free abelian pro-$p$ group. (2) For $k\ge1$, $U_k=1+\pi^k\F[[\pi]]$ is not topologically finitely
generated; in particular no open subgroup of $U$ is contained in a finitely generated $\Z_p$-module.
\end{lemma}
\begin{proof}
(1) $U$ is the inverse limit of the finite $p$-groups $U/U_k$. If $x\ne0$ has valuation $j\ge1$ and $p\nmid m$, then
$(1+x)^m=1+mx+\dots\ne1$; and $(1+x)^{p^k}=1+x^{p^k}\ne1$. (2) $U_k$ is abelian pro-$p$, so it is topologically
finitely generated if and only if $U_k/U_k^p$ is finite. Every element of $U_k^p$ is a power series in $\pi^p$. For
$k\le i<j$ with $p\nmid ij$, the quotient $(1+\pi^i)(1+\pi^j)^{-1}=1+\pi^i+\dots$ has a term of degree $i$, prime to
$p$, so it is not in $U_k^p$. Hence the classes of $1+\pi^j$, $j\ge k$, $p\nmid j$, are pairwise distinct in
$U_k/U_k^p$. A closed subgroup of a finitely generated $\Z_p$-module is finitely generated, which gives the last
claim.
\end{proof}

\section{The obstruction}
\begin{theorem}\label{thm:A}
Let $K$ be a number field and $\rho:\Gal(\bar K/K)\to\GL_r(\F[[\pi]])$ a continuous representation, with no condition
on ramification. Then $\det\rho(\Gal(\bar K/K))\cap U$ is a free $\Z_p$-module of rank at most
$r_2(K)+1+\delta_K\le[K:\Q]$. Consequently:
\begin{enumerate}
\item $\det\rho(\Gal(\bar K/K))$ has infinite index in $\F[[\pi]]^\times$;
\item $\rho(\Gal(\bar K/K))$ is not open in $\GL_r(\F[[\pi]])$, and contains no open subgroup of it.
\end{enumerate}
For $K=\Q$ the rank is at most $1$.
\end{theorem}

\begin{proof}
Put $\chi=\mathrm{pr}\circ\det\rho:\Gal(\bar K/K)\to U$, a continuous homomorphism; it factors through the
abelianization. Let $v$ be a finite place of $K$ not above $p$. By local class field theory the image of the inertia
group at $v$ in $\Gal(\bar K/K)^{ab}$ is the image of $O_v^\times=\mu(K_v)\times(1+\mathfrak m_v)$; the first factor is
finite, so it maps to the identity of the torsion-free group $U$, and the second is pro-$\ell$ with $\ell\ne p$, so its
image in the pro-$p$ group $U$ is trivial. Archimedean decomposition groups have order at most $2$ and also map
trivially. Hence $\chi$ factors through $\Gal(M/K)$, where $M$ is the maximal abelian extension of $K$ unramified
outside $p$. By global class field theory the pro-$p$ part of $\Gal(M/K)$ is a finitely generated $\Z_p$-module of
rank $r_2(K)+1+\delta_K$, and $0\le\delta_K\le r_1(K)+r_2(K)-1$ \cite[Ch.~X]{NSW}; the other parts map trivially into
$U$. So $\chi(\Gal(\bar K/K))$ is a torsion-free quotient of a finitely generated $\Z_p$-module of that rank, hence
free of rank at most $r_2(K)+1+\delta_K\le[K:\Q]$. Since $\mathrm{pr}$ is the identity on $U$,
$\det\rho(\Gal(\bar K/K))\cap U\subset\chi(\Gal(\bar K/K))$, and a closed subgroup of a free $\Z_p$-module of finite
rank is free of no larger rank. For $K=\Q$, $r_2=0$ and $\delta_\Q=0$.

(1) If $\det\rho(\Gal(\bar K/K))$ had finite index, it would be open in the compact group $\F[[\pi]]^\times$, and its
intersection with $U$ would be open in $U$, contradicting Lemma \ref{lem:U}(2). (2) An open subgroup of
$\GL_r(\F[[\pi]])$ contains $1+\pi^k M_r(\F[[\pi]])$ for some $k$, whose determinant contains
$\det\mathrm{diag}(a,1,\dots,1)=a$ for all $a\in U_k$; by (1) this is impossible.
\end{proof}

\begin{remark}
The contrast with the third line is arithmetic. The abelianized Galois group of $\Q$ is $\hat\Z^\times$, whose
torsion-free pro-$p$ quotient has rank $1$, whereas the abelianized Galois group of $\F_q(\theta)$ has, through wild
ramification, pro-$p$ quotients of infinite rank; this is what makes the Carlitz character surjective onto
$A_{\mathfrak L}^\times$. Theorem \ref{thm:A} is elementary and its one-dimensional case is classical; Böckle
\cite{Bo} studies representations of Galois groups of number fields with values in $\GL_n(\F_l[[T]])$ and notes that
his finiteness conjecture is, in dimension one, equivalent to Leopoldt's conjecture.
\end{remark}

\section{Rank one over $\Q$}
Let $\chi_{\rm cyc}:\Gal(\bar\Q/\Q)\to\Z_p^\times$ be the cyclotomic character. Put $\gamma=1+p$ if $p$ is odd and
$\gamma=5$ if $p=2$, and write uniquely $\chi_{\rm cyc}(\sigma)=\omega(\sigma)\gamma^{s(\sigma)}$ with $\omega(\sigma)$
in the torsion subgroup of $\Z_p^\times$ and $s(\sigma)\in\Z_p$. Since $U$ is a $\Z_p$-module, $u^{s}$ is defined for
$u\in U$, $s\in\Z_p$.

\begin{proposition}\label{prop:rank1}
The continuous characters $\chi:\Gal(\bar\Q/\Q)\to\F[[\pi]]^\times$ are exactly the maps
\[
\chi(\sigma)=\varepsilon(\sigma)\,u^{s(\sigma)},
\]
where $\varepsilon$ is a character of finite order with values in $\F^\times$ and $u\in U$.
\end{proposition}

\begin{proof}
Such maps are continuous characters. Conversely, $\chi$ factors through $\Gal(\bar\Q/\Q)^{ab}$, which the action on all roots of unity
identifies with $\hat\Z^\times=\prod_\ell\Z_\ell^\times$ (Kronecker--Weber), the $\Z_p^\times$-component being
$\chi_{\rm cyc}$. Write $\chi=\varepsilon\cdot\chi_1$ with
$\varepsilon$ the $\F^\times$-component, of finite order, and $\chi_1=\mathrm{pr}\circ\chi$. As in the proof of
Theorem \ref{thm:A}, $\chi_1$ is trivial on $\Z_\ell^\times$ for $\ell\ne p$ and on the torsion of $\Z_p^\times$. The
torsion-free part of $\Z_p^\times$ is $\gamma^{\Z_p}$; with $u=\chi_1(\gamma)$, continuity gives
$\chi_1(\gamma^s)=u^s$, that is $\chi_1(\sigma)=u^{s(\sigma)}$.
\end{proof}

For $\F[[\pi]]=\F_p[[T]]$ and $u=1+T$ this is the cyclotomic Iwasawa character
$\Gal(\bar\Q/\Q)\to\Gal(\Q_\infty/\Q)\to\Z_p[[T]]^\times$, $\gamma\mapsto1+T$, reduced modulo $p$. Proposition
\ref{prop:rank1} says that, in rank one, the fourth line consists of finite twists of its specializations
$T\mapsto u-1$. It plays there the role that the Carlitz module plays in the third line, with a Galois image of rank
one instead of infinite rank.

\section{The largest possible image is attained}
By Theorem \ref{thm:A}, the best one can ask of a representation in the fourth line is that its image meet
$\SL_r(\F[[\pi]])$ in an open subgroup, its determinant being then of the form described in Proposition
\ref{prop:rank1} when $K=\Q$. For $r=2$ this is attained:

\begin{proposition}[Hida {\cite{Hi13}}]\label{prop:hida}
Let $p\ge5$. If an irreducible component of the spectrum of the big ordinary Hecke algebra does not have complex
multiplication, then, under mild assumptions, the image of its mod $p$ Galois representation contains an open
subgroup of $\SL_2(\F_p[[T]])$, for the canonical weight variable $T$.
\end{proposition}

These representations can be realized in the ordinary parts of the $p$-adic Tate modules of the tower of modular
Jacobians $J_1(Np^k)$, $k\ge1$, over $\Q$ \cite{MW86}. They are therefore geometric in origin, have coefficients of
characteristic $p$, are acted on by $\Gal(\bar\Q/\Q)$, and by Theorem \ref{thm:A} and Proposition \ref{prop:hida} their
image is as large as the fourth line allows. For arbitrary $r$ the bound is attained as well, by representations
that are not known to be geometric (Theorem \ref{thm:every} below).

\begin{question}
Is there a category of objects over number fields, with an action of a ring isomorphic to $\F_q[T]$, whose
$\mathfrak L$-adic Tate modules are free of rank $r$ over $A_{\mathfrak L}$, which contains the mod $p$ reductions of
Hida's towers of ordinary Tate modules as its rank two examples and the Iwasawa character of Proposition
\ref{prop:rank1} as its rank one example? We propose such objects as candidates for the fourth line of \cite{GL20}.
\end{question}

\section{The four lines compared}
The proof of Theorem \ref{thm:A} compares two numbers attached to a line of the table: the rank $a$ of the
largest torsion-free pro-$\ell$ quotient of the abelianized Galois group of the base field, where $\ell$ is the
residue characteristic of the coefficients, and the rank $b$ of the group of principal units of the coefficient ring.
If $a<b$ the image of $\det\rho$ has infinite index, so no Galois image can be open.

\begin{proposition}\label{prop:four}
For the four lines of the table:
\begin{center}
\begin{tabular}{llcc}
line & base field, coefficients & $a$ & $b$\\
1 & $\Q$, $\Z_l$ & $1$ & $1$\\
2 & $\F_q(\theta)$, $\Z_l$ ($l\ne p$) & $1$ & $1$\\
3 & $\F_q(\theta)$, $A_{\mathfrak L}$ & $\infty$ & $\infty$\\
4 & $\Q$, $A_{\mathfrak L}$ & $1$ & $\infty$
\end{tabular}
\end{center}
In particular the fourth line is the only one in which this determinant argument forbids an open Galois image.
\end{proposition}

\begin{proof}
The values of $b$: the principal units of $\Z_l$ form a group isomorphic to $\Z_l$ times a finite group, and those of
$A_{\mathfrak L}\cong\F[[\pi]]$ form the group $U$ of Lemma \ref{lem:U}, of infinite rank. Line 1: by Kronecker--Weber the abelianized Galois
group of $\Q$ is $\hat\Z^\times$, whose largest torsion-free pro-$l$ quotient is $\Z_l$. Line 2: if
$K=\F_q(\theta)$ and $l\ne p$, a continuous character of $\Gal(K^{\rm sep}/K)$ into a torsion-free pro-$l$ group kills
every inertia group, whose image is the image of $\F_v^\times\times(1+\mathfrak m_v)$, a finite group times a pro-$p$
group; it is therefore unramified everywhere and factors through $\Gal(\bar\F_q K/K)\cong\hat\Z$, since $K$ has class
number one and no non-constant everywhere unramified abelian extension. Line 3: the $\mathfrak L$-adic character of
the Carlitz module maps $\Gal(K^{\rm sep}/K)$ onto $A_{\mathfrak L}^\times$ \cite{Hay74}, so $a=\infty$. Line 4: Theorem
\ref{thm:A}. The last assertion follows as in the proof of Theorem \ref{thm:A}(2).
\end{proof}

\begin{remark}
In lines 1 to 3 the determinant does not prevent open images; they occur in line 1 for elliptic curves over $\Q$
without complex multiplication, and in line 3 for Drinfeld modules \cite{PR09}. The fourth line is
thus distinguished by a single arithmetic fact: a number field has only finitely many independent $\Z_p$-extensions,
whereas the coefficient ring of the third line has a unit group of infinite rank.
\end{remark}

\section{The bound is attained in every rank}
In this section $p$ is odd and $\Lambda=\F_p[[t]]$. Let $I_1\subset\SL_r(\Lambda)$ be the pro-$p$ Iwahori subgroup:
the matrices of determinant $1$ that are upper unitriangular modulo $t$. Give the matrix $t^kE_{ij}$ the height
$h(t^kE_{ij})=kr+j-i$, and for $n\ge1$ let $\Lambda_n\subset M_r(\Lambda)$ be the set of matrices whose $(i,j)$ entry has
$t$-adic valuation at least $\lceil(n-j+i)/r\rceil$, that is, which are combinations of terms of height $\ge n$. Then
$\Lambda_a\Lambda_b\subset\Lambda_{a+b}$, and $F_n=(1+\Lambda_n)\cap\SL_r(\Lambda)$ is a decreasing chain of open normal
subgroups of $I_1=F_1$ with trivial intersection. For $g=1+X\in F_a$, $h=1+Y\in F_b$ one has
$[g,h]\equiv1+(XY-YX)\bmod\Lambda_{a+b+1}$, and $(1+X)^p=1+X^p\in F_{pa}$. Hence $\mathfrak n=\bigoplus_{n\ge1}F_n/F_{n+1}$
is a graded Lie algebra over $\F_p$, isomorphic to the span of the trace-zero elements of $\mathfrak{sl}_r\otimes\F_p[t]$
of positive height. Its degree one part has the basis $e_i=E_{i,i+1}$ $(1\le i\le r-1)$ and $e_0=tE_{r,1}$.

\begin{lemma}\label{lem:iwahori}
Let $p$ be odd and $r\ge2$. The Lie algebra $\mathfrak n$ is generated by $e_0,\dots,e_{r-1}$. Consequently the closure
of $[I_1,I_1]$ and the Frattini subgroup $\Phi(I_1)$ are both equal to $F_2$, $I_1$ is topologically generated by $r$
elements, and $F_2$ contains the principal congruence subgroup of level $2$ of $\SL_r(\Lambda)$.
\end{lemma}

\begin{proof}
Index rows and columns by $\mathbb Z$, periodically modulo $r$, and write $\tilde E_{a,b}=t^kE_{\bar a,\bar b}$ where
$b-a=kr+\bar b-\bar a$ with $\bar a,\bar b\in\{1,\dots,r\}$; its height is $b-a$. For $a<b<c$,
$[\tilde E_{a,b},\tilde E_{b,c}]=\tilde E_{a,c}$ if $r\nmid c-a$, and
$[\tilde E_{a,b},\tilde E_{b,c}]=\tilde E_{a,c}-\tilde E_{b,b+c-a}$ if $r\mid c-a$. The degree one elements are the
$\tilde E_{a,a+1}$. Let $\mathfrak s$ be the subalgebra they generate. We show by induction on the height $m\ge2$
that $\mathfrak s$ contains every $\tilde E_{a,a+m}$ with $r\nmid m$ and every $\tilde E_{a,a+m}-\tilde E_{b,b+m}$
with $r\mid m$. If $r\mid m$, the second formula with $c=a+m$ and $a<b<c$ gives $\tilde E_{a,a+m}-\tilde E_{b,b+m}$
from two terms of smaller height not divisible by $r$ (as $0<b-a<m$ may be chosen with $r\nmid b-a$, e.g.
$b=a+1$). If $r\nmid m$ and $r\nmid m-1$, then $\tilde E_{a,a+m}=[\tilde E_{a,a+m-1},\tilde E_{a+m-1,a+m}]$. If
$r\mid m-1$ and $r\ge3$, then $r\nmid 2$ and $r\nmid m-2$, and
$\tilde E_{a,a+m}=[\tilde E_{a,a+2},\tilde E_{a+2,a+m}]$. If $r=2$ and $m$ is odd, then
$[\tilde E_{a,a+m-1}-\tilde E_{a+1,a+m},\tilde E_{a+m-1,a+m}]=2\tilde E_{a,a+m}$ (a direct computation with
$t^kh$, $h=E_{11}-E_{22}$), and $2$ is invertible. Since the differences $\tilde E_{a,a+m}-\tilde E_{b,b+m}$ span
$t^{m/r}$ times the trace-zero diagonal matrices, $\mathfrak s=\mathfrak n$.

As $\mathfrak n$ is generated in degree one, $\mathfrak n_n=[\mathfrak n_1,\mathfrak n_{n-1}]$ for $n\ge2$. By the
commutator formula, commutators of elements of $F_1$ and $F_{n-1}$ give all classes of $F_n/F_{n+1}$; as the
closed subgroup $C=\overline{[I_1,I_1]}$ satisfies $CF_{n+1}\supset F_n$ for all $n\ge2$, we get $C\supset F_2$.
Conversely $F_1/F_2\cong\mathfrak n_1$ is elementary abelian ($[e_i,e_j]$ and $e_i^p$ have height $\ge2$), so
$\Phi(I_1)\subset F_2\subset C\subset\Phi(I_1)$, and $d(I_1)=\dim\mathfrak n_1=r$. A matrix $1+X$ with $X\equiv0\bmod t^2$
has all terms of height $\ge2r-(r-1)\ge2$.
\end{proof}

Let $K=\Q(\mu_p)$, $\Delta=\Gal(K/\Q)$, $\omega:\Delta\to\F_p^\times$ the cyclotomic character modulo $p$, $M$ the
maximal pro-$p$ extension of $K$ unramified outside $p$, and $\Gamma=\Gal(M/K)$. If $p$ is regular, $\Gamma$ is a
free pro-$p$ group of rank $(p+1)/2$, and its Frattini quotient $\Gamma/\Phi(\Gamma)$, as an $\F_p[\Delta]$-module,
contains the trivial character and each odd power of $\omega$ exactly once, and no other character
\cite[\S3--4]{Gr16}.

\begin{theorem}\label{thm:every}
Let $p$ be a regular prime and $r\ge2$ with $p\ge4\lfloor r/2\rfloor+1$. There is a continuous representation
$\rho:\Gal(\bar\Q/\Q)\to\GL_r(\F_p[[t]])$, unramified outside $p$ and $\infty$, such that
\begin{enumerate}
\item $\rho(\Gal(\bar\Q/\Q))\cap\SL_r(\F_p[[t]])$ is open in $\SL_r(\F_p[[t]])$;
\item $\det\rho=\varepsilon\cdot(1+t)^{rs}$, with $\varepsilon$ of finite order and $s$ as in Section 4, so that the
pro-$p$ part of $\det\rho(\Gal(\bar\Q/\Q))$ is free of rank one.
\end{enumerate}
In particular the image of $\rho$ is open in $\{g:\det g\in\det\rho(\Gal(\bar\Q/\Q))\}$: it is as large as Theorem
\ref{thm:A} allows.
\end{theorem}

\begin{proof}
\emph{Choice of characters.} The odd residues $c$ modulo $p-1$ with $2c\not\equiv0$ fall into
$\lfloor(p-1)/4\rfloor$ pairs $\{c,-c\}$. Take $\lfloor r/2\rfloor$ such pairs, and add the residue $0$ if $r$ is odd:
this gives $r$ distinct residues $c_1,\dots,c_r$, each odd or $0$, with $0$ at most once and
$c_1+\dots+c_r\equiv0$. Choose integers $a_i$ with $a_i-a_{i+1}\equiv c_i$ $(i<r)$; then $a_r-a_1\equiv c_r$. Put
$\delta(\sigma)=\mathrm{diag}(\omega(\sigma)^{a_1},\dots,\omega(\sigma)^{a_r})$. Conjugation by $\delta(\sigma)$
preserves each $F_n$ and acts on $e_i$ $(1\le i<r)$ by $\omega^{c_i}$ and on $e_0$ by $\omega^{c_r}$. So
$F_1/F_2$ is, as a $\Delta$-module, the sum of the distinct characters $\omega^{c_1},\dots,\omega^{c_r}$, and there
is a $\Delta$-equivariant surjection $\pi:\Gamma\to\Gamma/\Phi(\Gamma)\to F_1/F_2$.

\emph{Lifting.} Since $|\Delta|$ is prime to $p$, $G=\Gal(M/\Q)=\Gamma\rtimes\Delta$ and $E=F_1\rtimes\delta(\Delta)$ is
a subgroup of $\GL_r(\Lambda)$. Put $E_n=E/F_n$. The map $\varphi_2(x\sigma)=(\pi(x),\delta(\sigma))$ is a homomorphism
$G\to E_2$, because $\pi$ is equivariant. Since $\Gamma$ is free pro-$p$ and is a $p$-Sylow subgroup of $G$,
$\mathrm{cd}_p(G)=1$ \cite[I.3.3]{Se}, so every embedding problem for $G$ with finite $p$-group kernel has a solution
\cite[I.3.4]{Se}; as $E_{n+1}\to E_n$ has kernel the finite $p$-group $F_n/F_{n+1}$, we lift $\varphi_2$
successively to compatible $\varphi_n:G\to E_n$, and obtain $\varphi:G\to E$. The image $\varphi(\Gamma)$ is
pro-$p$, hence contained in $F_1$; it maps onto $F_1/F_2=F_1/\Phi(F_1)$ (Lemma \ref{lem:iwahori}), so
$\varphi(\Gamma)=F_1$.

\emph{Twist.} Let $\rho_0$ be $\varphi$ composed with $\Gal(\bar\Q/\Q)\to G$; it is unramified outside $p$ and
$\infty$, its image contains $I_1$, and $\det\rho_0(\Gal(\bar\Q/\Q))\subset\det\delta(\Delta)$ is finite. Let
$\psi=(1+t)^{s}$ be the character of Proposition \ref{prop:rank1} with $u=1+t$, also unramified outside $p$, and
$\rho=\rho_0\psi$. Scalars are central, so $\overline{[\mathrm{im}\rho,\mathrm{im}\rho]}=
\overline{[\mathrm{im}\rho_0,\mathrm{im}\rho_0]}\supset\overline{[I_1,I_1]}=F_2$, which is open in
$\SL_r(\Lambda)$ by Lemma \ref{lem:iwahori}; this gives (1). For (2), $\det\rho=\det\rho_0\cdot(1+t)^{rs}$, and
$(1+t)^{r\Z_p}\cong\Z_p$ since $U$ is torsion-free. The last assertion follows since $\mathrm{im}\rho$ contains an
open subgroup of the kernel of $\det$ on the group in question and maps onto its image under $\det$.
\end{proof}

\begin{remark}
(1) Greenberg \cite{Gr16} proved the $p$-adic analogue: under the same condition on $(r,p)$ there are
$\rho:\Gal(\bar\Q/\Q)\to\GL_r(\Z_p)$, unramified outside $p$, with open image. The proof above follows his strategy,
with the Sylow subgroup of $\SL_r(\Z_p)$ replaced by $I_1$; in characteristic $p$ the twist by the Iwasawa character
cannot make the image open, in accordance with Theorem \ref{thm:A}, and only the determinant of rank one survives.

(2) Theorem \ref{thm:every} concerns $A_{\mathfrak L}\cong\F_p[[\pi]]$, that is $q=p$ and $\deg\mathfrak L=1$. Over
$K=\Q(\mu_p)$ itself no character condition is needed: the same argument shows that for $\F=\F_{p^f}$ and
$rf\le(p+1)/2$ there are $\rho:\Gal(\bar K/K)\to\GL_r(\F[[\pi]])$, unramified outside $p$, with image meeting
$\SL_r(\F[[\pi]])$ in an open subgroup and determinant of pro-$p$ rank one.

(3) For $r=2$ and $p\ge5$ regular, Theorem \ref{thm:every} gives representations with the same shape of image as
Hida's families modulo $p$ (Proposition \ref{prop:hida}), without modular forms and unramified outside $p$. They are
not known to come from geometry; the question of which of them, if any, are attached to objects of a fourth line
remains open.

(4) Regular primes are known to be numerous, but it is not known that there are infinitely many; so the theorem
reaches every rank $r$ for which a regular prime $p\ge4\lfloor r/2\rfloor+1$ is known.
\end{remark}

\section{A $\Lambda$-adic family joining the first and the fourth lines}
A Hida family is a representation with coefficients in a finite extension of $\Lambda=\Z_p[[t]]$: its arithmetic
specializations have coefficients in finite extensions of $\Z_p$, as in the first line, and its reduction modulo $p$ has
coefficients in $\F_p[[t]]$, as in the fourth line. The representations of Theorem \ref{thm:every} sit in such a
family, in every rank allowed there.

\begin{theorem}\label{thm:family}
Let $p$ and $r$ be as in Theorem \ref{thm:every}, and $\Lambda=\Z_p[[t]]$. There is a continuous representation
$\tilde\rho:\Gal(\bar\Q/\Q)\to\GL_r(\Lambda)$, unramified outside $p$ and $\infty$, such that
\begin{enumerate}
\item $\tilde\rho\bmod p:\Gal(\bar\Q/\Q)\to\GL_r(\F_p[[t]])$ has the properties (1) and (2) of Theorem
\ref{thm:every};
\item for every $x\in p\Z_p$, $x\ne0$, the specialization $\tilde\rho_x:\Gal(\bar\Q/\Q)\to\GL_r(\Z_p)$, $t\mapsto x$, has
open image;
\item $\det\tilde\rho=\tilde\varepsilon\cdot\kappa^r$, with $\tilde\varepsilon$ of finite order and
$\kappa:\Gal(\bar\Q/\Q)\to\Lambda^\times$, $\kappa=(1+t)^{s}$, the universal cyclotomic character of Iwasawa theory.
\end{enumerate}
\end{theorem}

\begin{proof}
Keep the notation of the proof of Theorem \ref{thm:every}, and let $\tilde\omega$ be the Teichm\"uller lift of $\omega$
and $\tilde\delta(\sigma)=\mathrm{diag}(\tilde\omega(\sigma)^{a_1},\dots,\tilde\omega(\sigma)^{a_r})\in\GL_r(\Z_p)$. Let
$\Pi\subset\SL_r(\Lambda)$ be the closed subgroup generated by $u_i=1+E_{i,i+1}$ $(1\le i<r)$ and $u_0=1+tE_{r,1}$. It
lies in the pro-$p$ group of matrices of $\SL_r(\Lambda)$ that are upper unitriangular modulo the maximal ideal
$(p,t)$, so it is a finitely generated pro-$p$ group. Since $\tilde\delta(\sigma)u_i\tilde\delta(\sigma)^{-1}=
u_i^{\tilde\omega(\sigma)^{c_i}}$ ($c_0:=c_r$), $\Pi$ is normalized by $\tilde\delta(\Delta)$. Reduction modulo $p$
maps the $u_i$ to the generators $1+e_i$ of $I_1$ of Lemma \ref{lem:iwahori}, so $\Pi\to I_1$ is onto, $d(\Pi)=r$, and
$\Pi/\Phi(\Pi)\to I_1/\Phi(I_1)$ is a $\Delta$-equivariant isomorphism. The iterated Frattini subgroups of $\Pi$ are
open, characteristic and form a basis of neighbourhoods of $1$; the lifting argument of Theorem \ref{thm:every}, applied
to the finite quotients of $\Pi\rtimes\tilde\delta(\Delta)$, gives $\tilde\varphi:G\to\Pi\rtimes\tilde\delta(\Delta)$
with $\tilde\varphi(\Gamma)=\Pi$. Let $\tilde\rho_0$ be $\tilde\varphi$ composed with $\Gal(\bar\Q/\Q)\to G$, and
$\tilde\rho=\tilde\rho_0\kappa$; $\kappa$ factors through the cyclotomic $\Z_p$-extension, so $\tilde\rho$ is unramified
outside $p$ and $\infty$, and (3) holds with $\tilde\varepsilon=\det\tilde\delta$. Modulo $p$, $\tilde\rho_0$ is a
representation $\rho_0$ as in the proof of Theorem \ref{thm:every} and $\kappa$ becomes $\psi$, which gives (1).

For (2), the image of $\tilde\rho_{0,x}$ contains the closed subgroup $H\subset\SL_r(\Z_p)$ generated by
$1+E_{i,i+1}$ and $1+xE_{r,1}$. By Cartan's theorem $H$ is a $p$-adic Lie group, and its Lie algebra
$L(H)\subset\mathfrak{sl}_r(\Q_p)$ contains $N$ whenever $1+N\in H$ with $N^2=0$, since then $1+\lambda N\in H$ for all
$\lambda\in\Z_p$ \cite[Ch.~9]{DDMS}. So $L(H)$ contains $E_{12},\dots,E_{r-1,r}$ and $E_{r,1}$ (here $x\neq0$), hence
all $E_{ij}$, $i\neq j$ (for $i>j$, $E_{i1}$ comes from $E_{ir}$ and $E_{r1}$, then $E_{ij}=[E_{i1},E_{1j}]$), so
$L(H)=\mathfrak{sl}_r(\Q_p)$ and $H$ is open in $\SL_r(\Z_p)$. As in Theorem \ref{thm:every}, the image of
$\tilde\rho_x$ then contains an open subgroup of $\SL_r(\Z_p)$, and its determinant contains $(1+x)^{r\Z_p}$, which is
open in $\Z_p^\times$ because $x\neq0$ and $1+p\Z_p$ is torsion-free. A closed subgroup of $\GL_r(\Z_p)$ with these two
properties has Lie algebra $\mathfrak{gl}_r(\Q_p)$, hence is open.
\end{proof}

\begin{remark}
(1) For $x=p$ the group $H$ is the pro-$p$ Iwahori subgroup of $\SL_r(\Z_p)$, the Sylow subgroup used by Greenberg
\cite{Gr16}: the same graded argument as in Lemma \ref{lem:iwahori}, with $p$ in place of $t$, applies. Thus
$\tilde\rho_p$ is a representation of Greenberg's type, and $\tilde\rho\bmod p$ is a representation of the fourth line
with the largest allowed image: both are fibres of the single family $\tilde\rho$ over $\mathrm{Spec}\,\Lambda$.

(2) For $r=2$ this is the shape of a Hida family: open image at the specializations (as for modular forms without
complex multiplication) and, modulo $p$, an image containing an open subgroup of $\SL_2(\F_p[[t]])$ (Proposition
\ref{prop:hida}). The difference is that the specializations of $\tilde\rho$ are not known to be geometric; for $r\ge3$
representations with open image in $\GL_r(\Z_p)$ are not expected to come from automorphic forms in general.

(3) This suggests a precise form of the question of Section 5: the objects of the fourth line should be the reductions
modulo $p$ of $\Lambda$-adic families whose arithmetic specializations are objects of the first line.
\end{remark}

\section{Irregular primes}
Theorems \ref{thm:every} and \ref{thm:family} use $K=\Q(\mu_p)$, which needs $p$ regular. A subfield of $\Q(\mu_p)$
suffices, and this reaches most irregular primes. Call $k$ an \emph{irregular index} of $p$ if $k$ is even,
$2\le k\le p-3$ and $p\mid B_k$.

\begin{theorem}\label{thm:irr}
Let $p$ be an odd prime for which the Kummer--Vandiver conjecture holds (this is known for $p<2^{31}$ \cite{HHO}). Let
$d\mid p-1$ be such that $e=(p-1)/d$ is odd and divides no irregular index of $p$, and let $r\ge2$ with
$\lfloor r/2\rfloor\le\lfloor d/4\rfloor$. Then the conclusions of Theorems \ref{thm:every} and \ref{thm:family} hold
for $(p,r)$.
\end{theorem}

\begin{proof}
Let $F=\Q(\mu_p)$, $K\subset F$ the subfield of degree $d$, $H=\Gal(F/K)$ (of order $e$), $\Gamma_K$ the Galois group
of the maximal pro-$p$ extension of $K$ unramified outside $p$, and $A$ the $p$-part of the class group of $F$, with
eigenspaces $A^{\omega^i}$. Since $e$ is odd, $-1\notin H$, so $K$ is imaginary and $r_2(K)=d/2$; the characters of
$\Gal(K/\Q)$ are the $\omega^{ej}$, odd exactly when $j$ is odd.

\emph{Generators.} As $[F:K]$ is prime to $p$, restriction identifies $H^1(\Gamma_K,\F_p)$ with the $H$-invariants of
$H^1(G_{F,S},\F_p)\cong V\otimes\mu_p^{\otimes-1}$, where $S=\{p,\infty\}$ and, by Kummer theory,
$V=\{\alpha\in F^\times:(\alpha)=\mathfrak a^p\mathfrak p^n\}/F^{\times p}$, $\mathfrak p=(1-\zeta_p)$. The exact
sequence $0\to O_F[1/p]^\times/p\to V\to A[p]\to0$ is $\Delta$-equivariant. The first term has the characters $\omega$
($\mu_p$), $1$ (the valuation at $\mathfrak p$) and each even nontrivial $\omega^{2j}$ once (Dirichlet's unit theorem
and the semisimplicity of $\Z_p[\Delta]$). After the twist by $\omega^{-1}$ these give the trivial character and every
odd character once, and the $H$-invariant ones are the trivial character and the $d/2$ odd characters of
$\Gal(K/\Q)$. The term $A[p]^{\psi}$ contributes exactly when $\psi\omega^{-1}$ is a character $\chi$ of
$\Gal(K/\Q)$. If $\chi$ is odd, $\psi=\omega\chi$ is even and $A^{\psi}=0$, because the even part of $A$ is the
$p$-part of the class group of $F^+$, trivial by the Kummer--Vandiver conjecture. If $\chi=\omega^{m}$ is even,
$e\mid m$, then $\psi=\omega^{1+m}$ is odd; $A^{\omega}=0$, and for $m\ne0$ Herbrand's theorem \cite[Ch.~6]{Wa} says
that $A^{\omega^{1+m}}\ne0$ implies $p\mid B_k$ with $k\equiv-m\bmod p-1$, $2\le k\le p-3$; then $e\mid k$, which the
hypothesis excludes. (By Ribet's converse \cite{Ri76} the hypothesis on $e$ is also necessary for this argument.) Hence $d(\Gamma_K)=r_2(K)+1$, the Frattini quotient of $\Gamma_K$ contains the
trivial character and each odd character of $\Gal(K/\Q)$ once, and no other.

\emph{Freeness.} Leopoldt's conjecture holds for the abelian field $K$, so $\Gamma_K^{ab}\cong\Z_p^{r_2(K)+1}\times T$
with $T$ finite \cite[Ch.~X]{NSW}; $d(\Gamma_K)=r_2(K)+1$ forces $T=0$, that is, $K$ is $p$-rational, and $\Gamma_K$ is
free pro-$p$ of rank $r_2(K)+1$ \cite[\S3]{Gr16}.

\emph{Characters.} The odd $j$ modulo $d$ with $2j\not\equiv0$ form $\lfloor d/4\rfloor$ pairs $\{j,-j\}$. Taking
$\lfloor r/2\rfloor$ pairs, and $0$ if $r$ is odd, gives residues $c_1,\dots,c_r$ in $e\Z/(p-1)\Z$, distinct, each $0$ or
$e$ times an odd number, with sum $0$; the corresponding $a_i$ are multiples of $e$, so $\delta$ factors through
$\Gal(K/\Q)$. The proofs of Theorems \ref{thm:every} and \ref{thm:family} now apply word for word, with
$\Gal(M/\Q)=\Gamma_K\rtimes\Gal(K/\Q)$.
\end{proof}

\begin{remark}
For $p$ regular one takes $d=p-1$ and recovers Theorems \ref{thm:every} and \ref{thm:family}. For irregular $p$:
$p=37$ ($k=32$) allows $d=12$ and $r\le7$; $p=157$ ($k=62,110$) allows $d=52$ and $r\le27$; $p=491$ ($k=292,336,338$)
allows $d=98$ and $r\le49$. Of the $28$ irregular primes below $500$, $23$ admit some $d\ge4$, hence $r=2$ and $r=3$ at
least; the exceptions are those with every admissible $d\le2$, such as $p=59$.
\end{remark}

\section{Multiquadratic fields: large ranks for small $p$}
For a fixed $p$, Theorems \ref{thm:every} and \ref{thm:irr} only reach $r<p$. Fields with many characters of order
two remove this limit, as in Greenberg's work \cite[\S6]{Gr16}.

\begin{lemma}\label{lem:zs}
Let $s\ge2$ and $m$ even. The group $\F_2^s$ contains $m$ distinct elements with sum $0$ if and only if
$4\le m\le2^s$ and $m\ne2^s-2$, or $m=0$.
\end{lemma}

\begin{proof}
No two distinct elements have sum $0$. The sum of all of $\F_2^s$ is $0$ for $s\ge2$, so the complement of a zero-sum
set is a zero-sum set; hence $m=2^s-2$ is impossible, and the sizes come in pairs $m$, $2^s-m$. Let $W$ be a subgroup
of order $4$; every coset of $W$ has sum $0$, and unions of cosets give all $m\equiv0\bmod4$, $4\le m\le2^s$. If
$m\equiv2\bmod4$ and $6\le m\le2^s-6$ (so $s\ge4$), take independent $e_1,\dots,e_4$, the set
$\{e_1,e_2,e_1+e_2,e_3,e_4,e_3+e_4\}$, and $W=\langle e_1,e_2\rangle$: this set meets only $4$ cosets of $W$, so adding
up to $2^{s-2}-4$ further cosets gives every $m=6+4j\le2^s-10$, and $m=2^s-6$ is the complement of the six-element
set.
\end{proof}

\begin{theorem}\label{thm:mq}
Let $p$ be an odd prime and $K$ a totally complex $p$-rational field with $\Gal(K/\Q)\cong(\Z/2)^t$, $t\ge3$. Let
$r\in\{m,m+1\}$ with $m$ even, $4\le m\le2^{t-1}$, $m\ne2^{t-1}-2$. Then the conclusions of Theorems \ref{thm:every}
and \ref{thm:family} hold for $(p,r)$, with ``unramified outside $p$ and $\infty$'' replaced by ``unramified outside $p$,
$\infty$ and the primes ramified in $K$''.
\end{theorem}

\begin{proof}
Let $\Omega=\Gal(K/\Q)$ and $c\in\Omega$ the complex conjugation, which is nontrivial. The odd characters form the
coset $\chi_0\Omega^+$ of the group $\Omega^+\cong\F_2^{t-1}$ of even characters. Since $K$ is $p$-rational and $\Omega$
has exponent $2\mid p-1$, $\Gamma_K$ is free pro-$p$ of rank $r_2(K)+1=2^{t-1}+1$ and its Frattini quotient contains the
trivial character and each odd character exactly once \cite[\S3]{Gr16}. By Lemma \ref{lem:zs} there are distinct
$\eta_1,\dots,\eta_m\in\Omega^+$ with product $1$; then $\chi_i=\chi_0\eta_i$ are $m$ distinct odd characters with
product $\chi_0^m=1$, and for $r=m+1$ we add $\chi_{m+1}=1$. Put $\psi_1=1$, $\psi_{i+1}=\psi_i\chi_i^{-1}$ and
$\delta=\mathrm{diag}(\psi_1,\dots,\psi_r)$, with values $\pm1$; conjugation by $\delta$ acts on $e_i$ by $\chi_i$
$(i<r)$ and on $e_0$ by $\psi_r=\chi_r$. The rest of the proofs of Theorems \ref{thm:every} and \ref{thm:family} applies
with $\Gal(M/\Q)=\Gamma_K\rtimes\Omega$, $\Omega$ of order prime to $p$; the field $M$ is unramified over $K$ outside
$p$, so $M/\Q$ is unramified outside $p$, $\infty$ and the primes ramified in $K$.
\end{proof}

\begin{corollary}\label{cor:mq}
The conclusions of Theorems \ref{thm:every} and \ref{thm:family} hold:
\begin{enumerate}
\item for $p=3$ and every $r$ with $4\le r\le33$, $r\ne30,31$;
\item for $p=5$ and for $p=7$, and every $r$ with $2\le r\le65$, $r\ne62,63$.
\end{enumerate}
\end{corollary}

\begin{proof}
The field $\Q(\sqrt{-1},\sqrt{13},\sqrt{145},\sqrt{209},\sqrt{269},\sqrt{373})$ ($t=6$), found by Greenberg and
Pollack, is $3$-rational \cite{BR20}, \cite{Gras17}; the fields $\Q(\sqrt2,\sqrt3,\sqrt{11},\sqrt{47},\sqrt{97},
\sqrt{4691},\sqrt{-178290313})$ and $\Q(\sqrt2,\sqrt5,\sqrt{11},\sqrt{17},\sqrt{41},\sqrt{619},\sqrt{-816371})$ ($t=7$)
are $5$-rational and $7$-rational respectively \cite[Table~1]{BR20}. All three contain an imaginary quadratic
field, so, being Galois over $\Q$, they are totally complex. Theorem \ref{thm:mq} gives the ranks $r\ge4$ listed; for
$p=5,7$ the ranks $r=2,3$ come from Theorem \ref{thm:every}.
\end{proof}

\begin{remark}
(1) For $p=3$ the ranks $r=2,3$ are out of reach of this method with any field: a character with values in
$\F_3^\times=\{\pm1\}$ is its own inverse, so two distinct characters never have product $1$, and Lemma \ref{lem:zs}
excludes $m=2$.

(2) The $p$-rationality of the three fields is quoted, not checked here. Greenberg conjectured that for every odd $p$
and every $t$ there is a $p$-rational field with Galois group $(\Z/2)^t$ \cite[Conj.~4.8]{Gr16}; if it holds with
totally complex fields, Theorem \ref{thm:mq} gives every rank $r\ge4$ for every odd $p$.

(3) Lemma \ref{lem:zs} is a slight sharpening of the range $4\le n\le2^{t-1}-3$ stated after \cite[Prop.~6.7]{Gr16}
in \cite{BR20}; the difference only concerns which sets of characters are available.
\end{remark}

\section{Theorem \ref{thm:A} is sharp over every number field}
\begin{theorem}\label{thm:sharp}
Let $K$ be a number field, and let $(p,r)$ be a pair covered by Theorem \ref{thm:every}, \ref{thm:irr} or \ref{thm:mq}
(for instance $p=5$ and $2\le r\le65$, $r\neq62,63$). There is a continuous $\rho:\Gal(\bar K/K)\to\GL_r(\F_p[[t]])$ such
that $\rho(\Gal(\bar K/K))\cap\SL_r(\F_p[[t]])$ is open in $\SL_r(\F_p[[t]])$ and the pro-$p$ part of
$\det\rho(\Gal(\bar K/K))$ is free of rank exactly $r_2(K)+1+\delta_K$, the bound of Theorem \ref{thm:A}. In
particular that bound cannot be improved for any $K$.
\end{theorem}

\begin{proof}
Let $\rho_0:\Gal(\bar\Q/\Q)\to\GL_r(\F_p[[t]])$ be as in the proof of Theorem \ref{thm:every} (or its variants): its
image contains $I_1$ and its determinant has finite image. The image of its restriction to the open subgroup
$\Gal(\bar K/K)$ has finite index in that of $\rho_0$, so it contains the principal congruence subgroup
$\Gamma_m=\{g\in\SL_r(\F_p[[t]]):g\equiv1\bmod t^m\}$ for some $m\ge1$. The closed commutator subgroup of $\Gamma_m$
contains $\Gamma_{2m}$: for $g\equiv1+t^mA\bmod t^{m+1}$ and $h\equiv1+t^kB\bmod t^{k+1}$ ($k\ge m$) one has
$[g,h]\equiv1+t^{m+k}[A,B]\bmod t^{m+k+1}$, and $[\mathfrak{sl}_r(\F_p),\mathfrak{sl}_r(\F_p)]=\mathfrak{sl}_r(\F_p)$ for
$p$ odd, so these commutators give every class of $\Gamma_{m+k}/\Gamma_{m+k+1}$, $k\ge m$. Let
$\tilde K$ be the compositum of all $\Z_p$-extensions of $K$; $\Gal(\tilde K/K)\cong\Z_p^{N}$ with
$N=r_2(K)+1+\delta_K$, and $\tilde K/K$ is unramified outside $p$. For $j_1<\dots<j_N$ prime to $p$, the elements
$u_i=1+t^{j_i}\in U$ are $\Z_p$-independent: if $\prod u_i^{a_i}=1$ with $a_i=p^{k_i}b_i$, $b_i\in\Z_p^\times$, then
$u_i^{a_i}=1+b_it^{j_ip^{k_i}}+\cdots$, and the exponents $j_ip^{k_i}$ are distinct, so the lowest one cannot cancel.
Let $\chi:\Gal(\bar K/K)\to\Gal(\tilde K/K)\cong\Z_p^N\to U$ send the $i$-th basis vector to $u_i$; it is injective on
$\Gal(\tilde K/K)$. Put $\rho=\rho_0|_{\Gal(\bar K/K)}\cdot\chi$. Scalars are central, so the closed commutator
subgroups of the images of $\rho$ and $\rho_0|_{\Gal(\bar K/K)}$ coincide; both contain $\Gamma_{2m}$, which is open
in $\SL_r(\F_p[[t]])$, and the first property holds. The pro-$p$
part of $\det\rho=\det\rho_0\cdot\chi^r$ is $\chi^r$, because $\det\rho_0$ has values in $\F_p^\times$; as
$u\mapsto u^r$ is injective on the torsion-free group $U$, its image is free of rank $N$.
\end{proof}

\begin{remark}
Over $\Q$, $N=1$ and Theorem \ref{thm:sharp} is Theorem \ref{thm:every}. Over $K=\Q(\mu_p)$ with $p$ regular, $N=(p+1)/2$:
the determinant can be as large as the cyclotomic theory allows, while the image of the third line, open in
$\GL_r$, remains out of reach by Theorem \ref{thm:A}. Theorems \ref{thm:A} and \ref{thm:sharp} together determine the
largest possible Galois image in the fourth line over every number field, for the pairs $(p,r)$ above: an open
subgroup of $\SL_r$, extended by a determinant whose pro-$p$ part has rank $r_2(K)+1+\delta_K$.
\end{remark}

\section{No algebraic Frobenius elements}
In the first three lines of the table the characteristic polynomials of Frobenius elements have coefficients in a
global ring, $\Z$ or $A$, independent of $l$ or $\mathfrak L$; this is what makes $L$-functions and compatible systems
possible. In the fourth line this fails already for the determinant. Let $\overline{\F(\pi)}^{\,\rm alg}\subset\F((\pi))$
denote the field of elements algebraic over $\F(\pi)$; when $\F[[\pi]]=A_{\mathfrak L}$ it is the set of elements
algebraic over $\F_q(\theta)$, and it contains $A$. For a prime $\ell\ne p$ write $s(\ell)=s(\mathrm{Frob}_\ell)$, so that
$\ell=\omega\gamma^{s(\ell)}$ in $\Z_p^\times$ with $\omega$ a root of unity (Section 4).

\begin{theorem}\label{thm:transc}
\begin{enumerate}
\item Let $\chi:\Gal(\bar\Q/\Q)\to\F[[\pi]]^\times$ be a continuous character with infinite image. Then
$\chi(\mathrm{Frob}_\ell)$ is transcendental over $\F(\pi)$ for all primes $\ell\ne p$ at which $\chi$ is unramified,
with at most one exception.
\item For the Iwasawa character $\psi=(1+t)^{s}:\Gal(\bar\Q/\Q)\to\F_p[[t]]^\times$ and distinct primes
$\ell_1,\dots,\ell_n$ not dividing $p\gamma$, the elements $\psi(\mathrm{Frob}_{\ell_i})=(1+t)^{s(\ell_i)}$ are
algebraically independent over $\F_p(t)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use the theorem of Allouche, Mend\`es France and van der Poorten \cite{AMP88} (see \cite{MP86} for $f=1+X$): if
$f\in1+X\F[[X]]$ is algebraic over $\F(X)$ and $f\neq1$, and $\lambda_1,\dots,\lambda_n\in\Z_p$, then
$f^{\lambda_1},\dots,f^{\lambda_n}$ are algebraically independent over $\F(X)$ if and only if
$1,\lambda_1,\dots,\lambda_n$ are linearly independent over $\Z$. Note first that integers $a_0,\dots,a_n$ with
$\sum_{i\ge1}a_is(\ell_i)=a_0$ satisfy $\prod_i\ell_i^{a_ie}=\gamma^{a_0e}$ in $\Q$, where $e$ is the order of the
torsion of $\Z_p^\times$; by unique factorization, $a_0=a_1=\dots=a_n=0$ if the $\ell_i$ are distinct and do not divide
$\gamma$; and if $a_0=0$ and the $\ell_i$ are distinct, then $a_1=\dots=a_n=0$ in any case. In particular
$s(\ell)\ne0$ for every $\ell$, and $s(\ell_2)/s(\ell_1)\notin\Q$ for $\ell_1\neq\ell_2$.

(2) follows, with $f=1+t$.

(1) By Proposition \ref{prop:rank1}, $\chi=\varepsilon u^{s}$ with $u\in U$, $u\ne1$. Suppose that
$\chi(\mathrm{Frob}_{\ell_i})=\varepsilon(\mathrm{Frob}_{\ell_i})u^{s(\ell_i)}$ is algebraic for two primes
$\ell_1\ne\ell_2$; the values of $\varepsilon$ are roots of unity, so $u^{s(\ell_1)}$ and $u^{s(\ell_2)}$ are algebraic.
Exchanging the two primes if necessary, $\lambda=s(\ell_2)/s(\ell_1)\in\Z_p$. Then $f=u^{s(\ell_1)}$ is algebraic,
$f\ne1$ because $U$ is torsion-free, and $f^\lambda=u^{s(\ell_2)}$ is algebraic; by the theorem quoted, $\lambda\in\Q$,
that is $as(\ell_2)=bs(\ell_1)$ with integers $(a,b)\ne(0,0)$, which is impossible.
\end{proof}

\begin{corollary}\label{cor:transc}
Let $\rho:\Gal(\bar\Q/\Q)\to\GL_r(\F[[\pi]])$ be continuous. If $\det\rho$ has infinite image, then for all but at most
one of the primes $\ell\ne p$ at which $\rho$ is unramified, the characteristic polynomial of $\rho(\mathrm{Frob}_\ell)$
has a coefficient which is transcendental over $\F(\pi)$. This applies to the representations of Theorems
\ref{thm:every}, \ref{thm:irr} and \ref{thm:mq}, and to every mod $p$ Hida family whose determinant has infinite image.
Equivalently: if the characteristic polynomials of $\rho(\mathrm{Frob}_\ell)$ have coefficients in $A$, or algebraic over
$\F_q(\theta)$, for two primes $\ell$, then $\det\rho$ has finite order.
\end{corollary}

\begin{remark}
(1) The exception in Theorem \ref{thm:transc}(1) occurs: for $p=3$, $\gamma=4$ and $s(2)=1/2$, so
$\psi(\mathrm{Frob}_2)=(1+t)^{1/2}$ is algebraic.

(2) In the third line the Carlitz character sends $\mathrm{Frob}_{\mathfrak p}$ to the monic generator of $\mathfrak p$,
an element of $A$. Corollary \ref{cor:transc} shows that the fourth line has no analogue of this: an object whose
Frobenius elements have characteristic polynomials over $A$, as a module with an action of $A$ would have, must have a
determinant of finite order, and the rank one objects of this kind are the characters of finite order. So the variable
$\pi$ of the fourth line cannot be the coordinate of a curve on which the object lives; it behaves as the weight variable
of Iwasawa and Hida theory, in accordance with Theorem \ref{thm:family} and the question of Section 5.

(3) The image of an infinite continuous representation is uncountable, whereas $\GL_r$ of the ring of algebraic power
series is countable; so no such representation has all its matrix entries algebraic. Semisimplicity matters here: if
$\psi_0,\psi_1,\dots$ are linearly independent characters $\Gal(\bar\Q/\Q)\to\F_p$ and $x=\sum_i\psi_i\pi^i$, then
$\sigma\mapsto\bigl(\begin{smallmatrix}1&x(\sigma)\\0&1\end{smallmatrix}\bigr)$ is continuous with infinite image, and
all its characteristic polynomials are $(X-1)^2$. We do not know whether there is a continuous \emph{semisimple}
$\rho:\Gal(\bar\Q/\Q)\to\GL_r(\F[[\pi]])$ with infinite image all of whose Frobenius characteristic polynomials have
algebraic coefficients; by Corollary \ref{cor:transc} its determinant would have finite order.
\end{remark}

\section{Geometric examples in every rank $r\le p$}
\begin{proposition}\label{prop:sym}
Let $p\ge5$ and let $\bar\rho:\Gal(\bar\Q/\Q)\to\GL_2(\F_p[[T]])$ be the mod $p$ representation of a Hida family as in
Proposition \ref{prop:hida}, so that its image contains an open subgroup of $\SL_2(\F_p[[T]])$. For $3\le r\le p$ let
$\rho_r=\mathrm{Sym}^{r-1}\bar\rho:\Gal(\bar\Q/\Q)\to\GL_r(\F_p[[T]])$. Then:
\begin{enumerate}
\item $\rho_r$ is absolutely irreducible over $\F_p((T))$ and has infinite image;
\item the image of $\rho_r$ is not open in $\{g:\det g\in\det\rho_r(\Gal(\bar\Q/\Q))\}$: its intersection with
$\SL_r(\F_p[[T]])$ is contained in the proper algebraic subgroup $\mathrm{Sym}^{r-1}(\GL_2)\cap\SL_r$, of dimension $3$.
\end{enumerate}
\end{proposition}

\begin{proof}
An open subgroup of $\SL_2(\F_p[[T]])$ contains the elements
$\bigl(\begin{smallmatrix}1&T^mx\\0&1\end{smallmatrix}\bigr)$ and their transposes for some $m$ and all
$x\in\F_p[[T]]$; these are Zariski dense in the two root subgroups, which generate $\SL_2$. So the image of $\bar\rho$ is
Zariski dense in a subgroup containing $\SL_2$ over $\F_p((T))$. For $r-1<p$ the representation $\mathrm{Sym}^{r-1}$ of
$\SL_2$ is absolutely irreducible in characteristic $p$, and irreducibility passes to a Zariski dense subgroup; this
gives (1). For (2), the image of $\rho_r$ lies in the image of the algebraic group $\GL_2$ under $\mathrm{Sym}^{r-1}$,
of dimension $4$, whose intersection with $\SL_r$ has dimension $3<r^2-1$; an open subgroup of
$\SL_r(\F_p[[T]])$ is Zariski dense in $\SL_r$, by the argument above applied to all root subgroups.
\end{proof}

\begin{remark}
The $\rho_r$ are geometric in the same sense as $\bar\rho$: they occur in the $(r-1)$-st tensor powers of the ordinary
parts of the Tate modules of the tower $J_1(Np^k)$. So the fourth line has irreducible members of geometric origin in
every rank $r\le p$, but with a three-dimensional image; the representations of Theorem \ref{thm:every} have the
largest image and no known geometric origin. Whether the two properties can be combined for $r\ge3$ is the form in
which the question of Section 5 remains open; the natural candidates are the reductions modulo $p$ of ordinary families
on groups of higher rank.
\end{remark}

\section*{Status}
Lemmas \ref{lem:U} and \ref{lem:iwahori}, Theorems \ref{thm:A}, \ref{thm:every}, \ref{thm:family} and \ref{thm:irr}
(the last one for the primes where the Kummer--Vandiver conjecture is known), Lemma \ref{lem:zs}, Theorems
\ref{thm:mq}, \ref{thm:sharp} and \ref{thm:transc} (the last one by reduction to the theorem of Allouche, Mend\`es France
and van der Poorten, which is quoted), Corollary \ref{cor:transc}, Proposition \ref{prop:sym} (from Hida's theorem, which is quoted), Corollary \ref{cor:mq} (with the $p$-rationality of the three fields quoted from \cite{BR20},
\cite{Gras17}), Propositions \ref{prop:rank1} and
\ref{prop:four} are proved here; the arguments are standard class field theory and pro-$p$ group theory, the
one-dimensional case is classical, and Theorem \ref{thm:every} follows the strategy of Greenberg \cite{Gr16}.
Proposition \ref{prop:hida} is quoted from Hida. The identification of the fourth line is a proposal, not a theorem.
The ancillary file \texttt{VERIF\_quatrieme\_ligne.py} checks, in pure Python, the regularity of the primes used, the
choice of characters for every $r$ allowed by $p\le71$, the generation of $\mathfrak n$ in degree one for $r\le5$,
$p\le11$ up to height $3r+2$, and, in four small cases, that $r$ elements generate $I_1$ modulo $t^N$ and that the
same elements with $t$ replaced by $p$ generate the pro-$p$ Iwahori subgroup of $\SL_r(\Z_p)$ modulo $p^N$; it also
computes the irregular indices of the primes below $500$ and the ranks given by Theorem \ref{thm:irr}, and checks
Lemma \ref{lem:zs} exhaustively for $s\le6$. These results
have not been checked by anyone else.

\subsection*{Acknowledgements}
The computations and the writing were carried out with the assistance of Claude (Anthropic).


\begin{thebibliography}{NSW}
\bibitem[Bo]{Bo} G. B\"ockle, \emph{Finiteness conjectures for $\F_l[[T]]$-analytic extensions of number fields},
preprint, available at the author's web page (Heidelberg).
\bibitem[AMP88]{AMP88} J.-P. Allouche, M. Mend\`es France, A. J. van der Poorten, \emph{Ind\'ependance alg\'ebrique de
certaines s\'eries formelles}, Bull. Soc. Math. France 116 (1988), 449--454.
\bibitem[BR20]{BR20} R. Barbulescu, J. Ray, \emph{Numerical verification of the Cohen--Lenstra--Martinet heuristics and
of Greenberg's $p$-rationality conjecture}, J. Th\'eor. Nombres Bordeaux 32 (2020), 159--177.
\bibitem[DDMS]{DDMS} J. D. Dixon, M. P. F. du Sautoy, A. Mann, D. Segal, \emph{Analytic pro-$p$ groups}, 2nd ed.,
Cambridge University Press, 1999.
\bibitem[GL20]{GL20} A. Grishkov, D. Logachev, \emph{Introduction to Anderson $t$-motives: a survey},
arXiv:2008.10657.
\bibitem[Gras17]{Gras17} G. Gras, \emph{On $p$-rationality of number fields. Applications -- PARI/GP programs},
Publ. Math. Fac. Sci. Besan\c{c}on (2019), arXiv:1709.06388.
\bibitem[Gr16]{Gr16} R. Greenberg, \emph{Galois representations with open image}, Ann. Math. Qu\'ebec 40 (2016),
83--119.
\bibitem[HHO]{HHO} W. Hart, D. Harvey, W. Ong, \emph{Irregular primes to two billion}, Math. Comp. 86 (2017),
3031--3049.
\bibitem[Hay74]{Hay74} D. R. Hayes, \emph{Explicit class field theory for rational function fields}, Trans. Amer.
Math. Soc. 189 (1974), 77--91.
\bibitem[Hi13]{Hi13} H. Hida, \emph{Image of $\Lambda$-adic Galois representations modulo $p$}, Invent. Math. 194
(2013), 1--40.
\bibitem[MW86]{MW86} B. Mazur, A. Wiles, \emph{On $p$-adic analytic families of Galois representations},
Compositio Math. 59 (1986).
\bibitem[MP86]{MP86} M. Mend\`es France, A. J. van der Poorten, \emph{Automata and the arithmetic of formal power
series}, Acta Arith. 46 (1986), 211--214.
\bibitem[NSW]{NSW} J. Neukirch, A. Schmidt, K. Wingberg, \emph{Cohomology of Number Fields}, 2nd ed., Springer,
2008.
\bibitem[PR09]{PR09} R. Pink, E. R\"utsche, \emph{Adelic openness for Drinfeld modules in generic characteristic},
J. Number Theory (2009).
\bibitem[Ri76]{Ri76} K. Ribet, \emph{A modular construction of unramified $p$-extensions of $\Q(\mu_p)$}, Invent.
Math. 34 (1976), 151--162.
\bibitem[Se]{Se} J.-P. Serre, \emph{Galois Cohomology}, Springer, 1997.
\bibitem[Wa]{Wa} L. C. Washington, \emph{Introduction to Cyclotomic Fields}, 2nd ed., Springer, 1997.
\end{thebibliography}
\end{document}